\documentclass[11pt]{article}
\usepackage[margin=0.89in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\title{Counting Positive Spectral Lines\\from Finite Stieltjes Samples with an Unknown Offset}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: 0009-0004-1291-515X}
\date{22 December 2026 (Rev.\ 2; disclosure and literature updated 26 December 2026)}
\begin{document}
\maketitle
\begin{abstract}
We distinguish \(K\) separated positive atoms from at most \(K-1\) using finitely many positive Stieltjes samples, with known total mass and an unknown additive offset. Any \(2K-1\) distinct fixed tags suffice, with a sharp deterministic-noise separation of order \(\Delta^{2K-2}\) in the minimum target gap \(\Delta\). Every fixed design with one fewer tag admits exact coincidences for all sufficiently small positive gaps. The lower example unfolds a positive Gaussian quadrature into an exact rational-data alias without losing positivity. By contrast, recovery of all \(K\) line parameters and the offset needs \(2K\) fixed tags. In the doublet case, the minimax error in the ordered lower-line weight has sharp order \(\min(1,\delta/\Delta^3)\), where \(\delta\) is the readout error. If mass is uncertain, retaining the saved tag requires calibration at order \(\Delta^{2K-2}\); one additional tag restores the separation order. These distinctions concern the specified rational forward map, not continuous Fourier data or a nonlinear pressure law.
\end{abstract}

\section{Model and design question}
A measurement is a value of
\[
 F_{\mu,b}(t)=b+\int\frac{d\mu(x)}{t+x},\qquad t>0 .
\]
The support of the positive atomic measure \(\mu\) is in a fixed interval \([a,B]\), \(0<a<B\), its total mass \(W>0\) is known, and \(b\) belongs to a fixed compact interval with nonempty interior. Each world has a single offset for all its tags. The offsets of two competing worlds are independently chosen. A tag set \(T\) is finite, predetermined and fixed as the gap and noise change. The data vector \(S_T(\mu,b)\) is observed with deterministic error at most \(\delta\) in maximum norm. All constants may depend on the fixed class and tags; nothing here gives uniform conditioning as the tags coalesce.

In Fourier super-resolution, Liu, He and Ammari distinguish model order from location recovery and obtain gap-dependent resolution limits \cite{LHA}. Liu and Ammari analyze amplitude and node recovery for positive near-colliding Fourier sources \cite{LA}. Here the decision is different: how many individual real samples suffice in a Stieltjes readout when a common offset is not calibrated? An exponent alone does not answer this question, since below the sample threshold there can be exact positive aliases at zero noise. The connection of Stieltjes-series Pad\'e approximation with Gaussian quadrature and orthogonal polynomials is classical \cite{ACMNS}. We use that connection as a construction ingredient; the finite fixed-tag model-order threshold with an unknown additive offset and the mass-calibration scale are the distinctions studied here.

For detection the target has exactly \(K\ge2\) atoms, each weight at least \(w_*>0\), with \(Kw_*<W\) and adjacent gaps at least \(\Delta\). The rival has one to \(K-1\) atoms and no lower bound on its gaps or its positive weights. Let \(d_T(\Delta)\) be the infimum of the maximum-norm distance between their data vectors.
\begin{theorem}[Detection threshold]\label{t:det}
For every fixed set of \(2K-1\) or more distinct positive tags, \(d_T(\Delta)\asymp\Delta^{2K-2}\) as \(\Delta\downarrow0\). If there are at most \(2K-2\) distinct fixed positive tags, then \(d_T(\Delta)=0\) for all sufficiently small positive \(\Delta\), with an exact alias between \(K\) and \(K-1\) actual lines. Perfect uniform deterministic testing at error radius \(\delta\) is possible exactly when \(2\delta<d_T(\Delta)\).
\end{theorem}
For example, three readings can detect a doublet against a single line at quadratic noise order, while five readings can detect a triplet against at most a doublet at quartic order. Below those sample counts, reducing noise alone cannot rectify the ambiguity.

\section{From true samples to moments}
\begin{lemma}[Uniform secant estimate]\label{l:secant}
Suppose two spectra have known equal total mass and at most \(r\) nodes in their combined lists, counting multiplicities between the worlds. Fix \(r\) distinct positive tags. Their offset difference and the differences of moments of degrees \(1,\ldots,r-1\) are bounded in absolute value by a fixed constant times the maximum difference of their sampled data. No lower bound on pole distances is required.
\end{lemma}
\begin{proof}
Take a monic product \(D(t)\) of \(r\) factors \(t+x\) containing all actual node factors, padding with repeated nodes if needed. With \(\beta\) the offset difference and \(G\) the full forward difference, \(DG=\beta D+N\), where \(\deg N\le r-2\): the coefficient at inverse first power at infinity vanishes by equal mass. Let \(\Lambda\) be the highest interpolation coefficient at the \(r\) tags. It annihilates \(N\), gives one on \(t^{r-1}\), and gives \(\sum_{t\in T}t\) on \(t^r\). Thus \(\Lambda D=\sum_{t\in T}t+\sum x>0\) is uniformly bounded away from zero. The data bound controls \(\Lambda(DG)\) and hence \(\beta\). It then bounds the values and all coefficients of \(N\) by interpolation at fixed tags. Comparing Laurent coefficients in \(N/D=\sum_{j\ge1}(-1)^j(M_j-\widetilde M_j)t^{-j-1}\) gives a triangular system with unit diagonal up to sign and bounded other entries, proving the moment bounds. The Laurent expansion is only used for this coefficient identity, not to approximate the recorded observations.
\end{proof}

\section{Sharp separation with enough tags}
Set \(n=K-1\). Let \(y_1,\ldots,y_n\) be the rival node list, repeating an existing node if needed, and \(q(x)=\prod_i(x-y_i)\). The integral of \(q^2\) vanishes for the rival. At target nodes \(x_0<\cdots<x_n\), monicity gives
\[
 1=\sum_{j=0}^n\frac{q(x_j)}{\prod_{k\ne j}(x_j-x_k)},\qquad
 \sum_{j=0}^n\frac1{|\prod_{k\ne j}(x_j-x_k)|}
 \le \frac{2^n}{n!\Delta^n}.
\]
Thus the target integral of \(q^2\) is at least \(w_*(n!/2^n)^2\Delta^{2n}\). Its coefficients are uniformly bounded and the constant moment cancels. Lemma~\ref{l:secant} with \(r=2n+1\) implies a matching lower bound on data separation.

For the upper bound use a fixed equally weighted measure \(\sigma\) of mass \(W\) on the scaled grid \(u_j=j-n/2\), \(0\le j\le n\), and its positive \(n\)-node Gaussian quadrature \(\tau_0\). Briefly, the degree-\(n\) monic orthogonal polynomial \(Q\) exists because degrees up to \(n\) have positive Gram form on that grid. It has \(n\) simple interior roots: otherwise multiplying by its interior sign-changing factors, of degree less than \(n\), yields a constant-sign product nonzero on the grid, contradicting orthogonality. Using its roots as tags and integrating the Lagrange polynomials gives exactness through degree \(2n-1\) by division by \(Q\). Each weight is positive by applying exactness to the square of its basis Lagrange polynomial. The first unmatched moment is \(\rho=\int Q^2\,d\sigma>0\) at degree \(2n\).

Push both spectra forward under \(x=m+h u\), where \(m=(a+B)/2\) and \(h=\Delta\). The target grid is legal for small \(h\) and the rival remains positive. Their equal-offset data differ by precisely \(\rho h^{2n}/D_h(t)\), with \(D_h\) the degree-\(2n+1\) product of their physical pole factors. This follows by the matched moments and the first unmatched moment; \(D_h(t)\ge(t+a)^{2n+1}\) at all fixed tags. This proves the upper bound. Both image classes are compact, allowing zero weights or coincident nodes only in a parametrization of the at-most-\(n\) rival. Their closed noise neighborhoods intersect exactly when \(2\delta\ge d_T(\Delta)\): a closest pair supplies its midpoint, and the converse is the triangle inequality. Outside the overlap the nearest-class rule works.

\section{Exact aliases with one fewer tag}
Take \(2n\) positive tags \(t_0,\ldots,t_L\), \(L=2n-1\). Keep the true scaled grid above; vary only the scaled rival and its offset. The \(n\)-node, mass-\(W\) rival has \(L\) free coordinates. Locally at \(\tau_0\), its moments of degrees \(1,\ldots,L\) form analytic coordinates. Indeed a row null direction would give a polynomial \(P\) of degree at most \(L\), with zero constant term, which takes a common value at the \(n\) rival nodes and has derivative zero at all of them. Subtracting the common value gives \(n\) double roots, hence \(P\) is zero. This uses positive weights and distinct nodes at \(\tau_0\), so the moment chart preserves positivity in an open neighborhood.

For \(j=1,\ldots,L\), use that chart to set the true-minus-rival scaled moment to \(h^{2n-j}\xi_j\), retaining the mass. Put \(z_i=t_i+m\). The raw difference \(g_i(h,\xi)\) with offsets removed obeys the \emph{exact} expansion
\[
 h^{-2n}g_i(h,\xi)=\sum_{j=1}^L(-1)^jz_i^{-j-1}\xi_j+R_i(h,\xi),\qquad
 R_i(h,\xi)=\int\frac{u^{2n}\,d(\sigma-\tau_{h,\xi})(u)}
 {z_i^{2n}(z_i+hu)} .
\]
This is the finite geometric identity, with its remainder retained. The right side is analytic near \(h=0\) and \(R_i(0,\xi)=\rho z_i^{-(2n+1)}\), independent of \(\xi\). The exact equations to solve are the \(L\) projected differences \(h^{-2n}(g_i-g_0)=0\). Their limiting linear part in \(\xi\) is invertible: putting \(s_i=1/z_i\), a null vector would produce a polynomial in \(s^2,\ldots,s^{2n}\) taking a common value at all \(2n\) distinct positive \(s_i\). After subtracting the constant, the polynomial would be either zero or a multiple of \(\prod_i(s-s_i)\). The latter has a nonzero linear coefficient, which the former expression lacks. Therefore only the zero vector is possible.

At \(h=0\) the projected affine equations have a finite solution; the Jacobian in \(\xi\) there is the invertible matrix just proved because the limiting remainders are independent of \(\xi\). The implicit function theorem gives exact projected agreement for all sufficiently small positive \(h\). The rival tends in scaled coordinates to the positive separated quadrature, so the pushed-forward rival has exactly \(n\) distinct positive atoms. Its allowed offset can be set to \(b_0+g_0\) for any fixed interior true offset \(b_0\), because \(g_0=O(h^{2n})\). The full samples then agree exactly. For fewer tags, augment the design once to \(2n\) fixed tags and restrict the resulting exact equality. This completes Theorem~\ref{t:det}.

\section{Recovery is a different decision}
\begin{theorem}[Recovery at fixed positive gap]
Within the separated \(K\)-line class with known mass, any \(2K\) fixed distinct positive tags give a uniformly bi-Lipschitz map in ordered location, weights and offset, for each fixed feasible positive gap floor. With nonempty parameter interior in the mass hyperplane, any fewer fixed tags admit exact parameter aliases.
\end{theorem}
\begin{proof}
The secant proof with \(r=2K\) gives identifiability by rational identity and uniqueness of poles and residues. The derivative of the forward map is
\[
 \dot b+\sum_i\frac{\dot w_i}{t+x_i}
       -\sum_i\frac{w_i\dot x_i}{(t+x_i)^2},\qquad \sum_i\dot w_i=0.
\]
Apply the same interpolation argument with \(D=\prod_i(t+x_i)^2\). Vanishing of all sampled derivatives forces the rational function to vanish, and its double and simple pole coefficients force all tangent coordinates to vanish. Compactness gives a least singular value bounded away from zero. A uniformly bounded second derivative provides a lower Lipschitz bound for sufficiently short parameter differences via Taylor's theorem. Compactness of separated pairs gives the bound away from the diagonal by injectivity. The upper Lipschitz bound follows from bounded derivative on the convex ordered parameter class. For fewer tags, augment to \(2K\); at an interior point the augmented map is a local diffeomorphism. Keeping the original coordinates fixed and varying an appended coordinate gives exact aliases.
\end{proof}

\begin{theorem}[Sharp doublet weight rate]
For \(K=2\) and four fixed distinct positive tags, the minimax error in the ordered lower-line weight under the stated deterministic noise is \(\asymp\min(1,\delta/\Delta^3)\), uniformly for sufficiently small positive gap floors.
\end{theorem}
\begin{proof}
By Lemma~\ref{l:secant}, the mean, variance \(v\), and third centered moment \(\kappa\) of the normalized spectrum differ between two worlds by \(O(\varepsilon)\), where \(\varepsilon\) is their sample-vector distance. For normalized lower weight \(p\), upper weight \(q=1-p\), and gap \(d\), one has \(v=pq d^2\) and standardized skewness \(s=\kappa/v^{3/2}=(2p-1)/\sqrt{pq}\). The floor ensures \(v\gtrsim\Delta^2\) and \(s\) bounded. Comparing the ratios with the larger variance in the denominator gives \(|s-s'|\le C\varepsilon(\Delta^{-3}+\Delta^{-2})\) using \(1-r^{3/2}\le(3/2)(1-r)\) for \(0\le r\le1\). The inverse in \(p\) is Lipschitz. At any observation the midpoint of the feasible weight range thus gives the upper bound, clipped by the fixed range.

For a converse set a fixed interior mean \(m\), common variance \(v=\Delta^2/4\), and choose positions \(m-\sqrt{vq/p}\) and \(m+\sqrt{vp/q}\) for \(p\) varying in a small fixed interval above \(1/2\). The weights and gap constraints hold for small \(\Delta\). With \(z=t+m\) and \(u=\sqrt v\,s\), the normalized transform equals \((z+u)/(z^2+uz-v)\). Two such transforms differ exactly by \(-v(u-u')/[(z^2+uz-v)(z^2+u'z-v)]\). In particular their sample difference is \(O(\Delta^3|p-p'|)\) with a common legal offset. Choosing \(|p-p'|\) a small constant times \(\min(1,\delta/\Delta^3)\) produces an indistinguishable midpoint observation, yielding the lower bound.
\end{proof}

The detection threshold uses fewer readings and answers a different question. For a same-data example, fix five tags and use the equal-weight, scaled three-node spectrum on \((-1,0,1)\). Replace its support by the roots of \(u^3-u+\eta(u^2-2/3)\) and choose weights matching the zeroth through second moments. For small fixed positive \(\eta\) the roots and weights remain legal, the root relation forces exact matching through the fourth moment, and the upper weight has derivative \(1/6\) at \(\eta=0\) by differentiating the three moment constraints. Pushing both spectra forward by \(x=m+2\Delta u\) yields true gaps at least \(\Delta\), a nonvanishing upper-weight difference, and data discrepancy \(O(\Delta^5)\) at the same five tags by the exact degree-six rational secant. Thus for example \(\delta=\Delta^{9/2}\) permits uniform triplet detection but not uniform estimation of the third weight. No complete three-line weight rate is claimed.

\section{How much mass calibration saves a tag?}
The preceding detection theorem saves one reading by fixing the total mass. The saving can be quantified without assuming exact calibration. Retain the detection model of Theorem~\ref{t:det} except that each world may independently have mass in \([W-\tau,W+\tau]\). Write \(p=2K-2\), \(r=p+1\), and \(d_{T,\tau}(\Delta)\) for the resulting distance.
\begin{theorem}[Calibration scale]\label{t:cal}
With \(r\) fixed distinct positive tags, there are constants \(c,C,C'>0\), independent of small \(\Delta,\tau\), such that
\[
 d_{T,\tau}(\Delta)\ge\max\{0,c\Delta^p-C\tau\},\qquad
 d_{T,\tau}(\Delta)\le C'\Delta^p.
\]
If \(\tau\) is at least a sufficiently large fixed multiple of \(\Delta^p\), then the two order classes have an exact positive alias for every sufficiently small positive \(\Delta\). With \(r+1\) fixed distinct positive tags, the sharp separation \(\Theta(\Delta^p)\) holds uniformly over any bounded small calibration band. The theorem specifies the calibration order, not a universal best constant.
\end{theorem}
\begin{proof}
For a pair of actual spectra with degree-\(r\) padded denominator \(D\), write \(DG=\beta D+N\) as before. The difference in total masses is \(m_0\); now \(\deg N\le r-1\) and its \(t^{r-1}\) coefficient is \(m_0\). At \(r\) tags the exact offset equation is
\[
 \Lambda(DG)=\beta\big(\textstyle\sum_{t\in T}t+\sum x\big)+m_0.
\]
With \(e=\|G|_T\|_\infty\), the same bounded interpolation estimates give \(|\beta|+\|N\|_{\rm coeff}\le C(e+|m_0|)\). The Laurent coefficient comparison controls all moment differences through degree \(p\), now including the constant moment, by \(C(e+2\tau)\). The squared rival polynomial still has target integral at least \(c\Delta^p\); its constant term is bounded and included in this estimate. At \(r+1\) tags the analogous highest-coefficient functional extracts \(\beta\) alone, since it annihilates all of \(N\). Thus the same moment differences are all controlled by \(Ce\) without a calibration term. The equal-mass quadrature constructed in Section 3 is legal for every band and supplies the upper bound at both counts.

For the exact \(r\)-tag alias, start with the same true scaled grid of mass \(W\) and the same positive quadrature. The small rival can now vary \emph{all} \(n\) weights independently. Its analytic moment chart has coordinates \(0,\ldots,2n-1\): a row null polynomial of degree at most \(2n-1\) must vanish with its derivative at all rival nodes, and hence is zero. For \(0\le j\le p-1\) set the true-minus-rival scaled moment to \(h^{p-j}\xi_j\). The geometric identity of Section 4 again gives an exact analytic extension after division of data differences by \(h^p\). With \(s_i=(t_i+m)^{-1}\), the limit is the evaluation of
\[
 L(s)=\sum_{j=0}^{p-1}(-1)^j\xi_j s^{j+1}+\rho s^{p+1}.
\]
After projection off constants, the full powers \(s,\ldots,s^p\) give an invertible linear part: a polynomial of degree at most \(p\) taking a constant value at the \(p+1\) distinct tags must be constant. Hence the analytic implicit function theorem gives exact projected equality for all small positive \(h=\Delta\); bounded scaled coordinates preserve positive masses and distinct physical nodes. The true mass remains \(W\) and the rival mass is \(W-h^p\xi_0(h)\). Its deviation is at most \(C''h^p\). In fact the coefficient at \(h=0\) is positive: at the limiting solution \(L(s)-c_*=\rho\prod_i(s-s_i)\), so \(\xi_0(0)=\rho\sum_i\prod_{j\ne i}s_j>0\) since \(p\) is even. Shifting the rival offset by the common spectral difference, of order \(h^p\), stays legal from an interior offset and cancels it at all tags.
\end{proof}
Thus when the target gap sets a small scale, a mass determination accurate only to a fixed instrumental tolerance cannot in general substitute for the last independent reading. The statement does not identify the optimal constant for the crossover band or apply to an additional unknown multiplicative response of the instrument.

\paragraph{Limitations.}
These are fixed-tag deterministic results for an exact finite Stieltjes readout, with exact total mass or the stated calibration band. They do not cover adaptive or gap-dependent designs, unknown response gain, higher-dimensional spectra, or nonlinear Lifshitz pressure. The rate bounds do not identify universal crossover constants. The verification package provides small exact-arithmetic examples and the source; the proofs do not depend on numerical tests.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\section*{Data and code availability}
The results are analytic. A standard-library Python diagnostic accompanies the source; its exact-arithmetic examples are not a substitute for the proofs. No external experimental data are used.


\begin{thebibliography}{9}
\bibitem{LHA} P. Liu, Y. He, and H. Ammari, \emph{A mathematical theory of resolution limits for super-resolution of positive sources}, \href{https://arxiv.org/abs/2211.13541}{arXiv:2211.13541}, v2, 2023.
\bibitem{LA} P. Liu and H. Ammari, \emph{Super-resolution of positive near-colliding point sources}, Information and Inference \textbf{12} (2023), 3087--3111, \href{https://doi.org/10.1093/imaiai/iaad048}{doi:10.1093/imaiai/iaad048}.
\bibitem{ACMNS} G. D. Allen, C. K. Chui, W. R. Madych, F. J. Narcowich, and P. W. Smith, \emph{Pad\'e approximation of Stieltjes series}, Journal of Approximation Theory \textbf{14} (1975), 302--316, \href{https://doi.org/10.1016/0021-9045(75)90077-5}{doi:10.1016/0021-9045(75)90077-5}.
\end{thebibliography}
\end{document}